\documentclass{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{tcolorbox}
\usepackage{tikz}

\usetikzlibrary{arrows.meta,angles,quotes}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The waist of the sphere via convex separation}}
\usepackage[nobysame, alphabetic]{amsrefs}

\renewcommand{\PrintDOI}[1]{DOI \href{https://doi.org/#1}{\nolinkurl{#1}}}
\usepackage[nameinlink,capitalize]{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\crefname{lemma}{Lemma}{Lemmas}

\newtheorem{corollary}[theorem]{Corollary}
\crefname{corollary}{Corollary}{Corollaries}
\theoremstyle{definition}

\newcommand{\rr}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}
\newcommand{\HH}{\mathcal H}
\newcommand{\dd}{\,d}
\newcommand{\G}{\mathcal G}
\newcommand{\LL}{\mathcal L}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\im}{im}
\title{The waist of the sphere via convex separation}

\author{Pablo Sober\'on}
\begin{document}
\begin{abstract}
Let $0\le k<n$ and let $Y$ be a metric space of covering dimension at most $k$. For every continuous function $f:S^n\to Y$, we find a fiber whose $(n-k)$-dimensional Hausdorff measure is at least the volume of an equatorial sphere $S^{n-k}$ and whose neighborhoods are at least as large as those of $S^{n-k}$ at every radius. The two estimates, which correspond to questions posed separately by Gromov in 2003, hold for the same fiber. The theorem extends to projected fibers of a compact space mapped non-null-homotopically to $S^n$. The main idea is to use convex separation and covering dimension to find a probability measure on a fiber that satisfies a mean value formula of the type satisfied by an equator. Once this measure is found, both sharp bounds follow from geometric comparisons that no longer involve the original function.
\end{abstract}

\maketitle

\begin{tcolorbox}
\section*{Disclaimer}
The results of this paper were found with heavy LLM use.  As I was working on simplifying and extending the results, the same LLM alerted me of Wang's recent Zenodo preprints \cites{WangHausdorff, WangCodimensionOne}.  The first one claims to prove Gromov's conjecture on Hausdorff measure when the image of the function is the Euclidean space $\rr^k$.  The second claims to establish both sharp waist inequalities for targets of covering dimension one.

The results below prove the full covering dimension conjecture and the Hausdorff measure conjecture simultaneously (in the same fiber).  I believe that the solutions to such beautiful conjectures deserve to be fully understood and discussed, instead of being washed away in a flood of results.  As I prepare human-written versions, focused on proper explanation of the methods, I decided to upload this preliminary version available in Hexagon. 
\end{tcolorbox}

\section{Introduction}
How large must a fiber of a continuous function be? The Borsuk--Ulam theorem tells us that some fiber of a continuous function $S^n\to\rr^n$ contains antipodal points. If the dimension of the target is smaller than $n$, we can ask for a fiber large enough to compare with a great subsphere. Gromov's waist of the sphere theorem gives a sharp answer in terms of the sizes of neighborhoods \cites{GromovWaist,GromovErratum}.

Denote the unit sphere in $\rr^{n+1}$ by $S^n$ and its uniform probability measure by $\sigma$. For $A\subset S^n$, write $A_r=\{x\in S^n:\dist(x,A)\le r\}$, where the distance is measured along the sphere. An equatorial sphere $S^m\subset S^n$ is the intersection of $S^n$ with an $(m+1)$-dimensional linear subspace.

\begin{theorem}[Gromov 2003, Memarian 2011 \cites{GromovWaist,Memarian}]\label{thm:gromov}
Let $0<k<n$ be integers and let $f:S^n\to\rr^k$ be a continuous function. There exists a point $y\in\rr^k$ such that
\[
 \sigma\big((f^{-1}(y))_r\big)\geq\sigma\big((S^{n-k})_r\big)
 \qquad\text{for all }r\geq0.
\]
\end{theorem}

It is important that the choice of $y$ is independent of $r$. The coordinate projection onto a $k$-dimensional space shows that these inequalities are sharp (see \cref{sharp}). As $r$ tends to zero, the theorem gives a lower bound on the $(n-k)$-dimensional lower Minkowski content of one fiber, defined for a set $A\subset S^n$ by
\[
 \liminf_{r\to0^+}\frac{\operatorname{vol}_n(A_r)}{\omega_k r^k},
\]
where $\operatorname{vol}_n$ is the unnormalized spherical volume and $\omega_k$ is the volume of the unit ball in $\rr^k$.

In the paper where he proved the waist theorem, Gromov raised two further questions \cite{GromovWaist}*{Sections 1(c) and 6.2.B}.
\begin{itemize}
\item Does the sharp neighborhood comparison hold for arbitrary $k$-dimensional metric targets?
\item Must some fiber of every continuous function $S^n\to\rr^k$ have $(n-k)$-dimensional Hausdorff measure at least the volume of $S^{n-k}$?
\end{itemize}
The second question is not a limiting case of the first. A fundamental difference between the two notions is that Hausdorff measure depends only on the metric restricted to the set, whereas Minkowski content measures how much ambient space the set occupies when slightly thickened. For compact smooth submanifolds the two notions agree with the usual volume, but for general compact sets they need not agree. For example, $A=\{0\}\cup\{1/j:j\ge1\}$ is countable, so $A\times A\subset\rr^2$ has zero one-dimensional Hausdorff measure. The $r$-neighborhood of $A$ in the line contains an interval of length of order $\sqrt r$, so the one-dimensional lower Minkowski content of $A\times A$ is positive. A sharp lower bound on one notion does not by itself give a sharp lower bound on the other.

We write $\HH^m$ for the $m$-dimensional Hausdorff measure normalized to agree with the usual $m$-dimensional volume on smooth submanifolds, and set $s_m=\HH^m(S^m)$. By the dimension of a metric space we mean its Lebesgue covering dimension. For a compact metric space, having covering dimension at most $k$ means that every finite open cover admits a finite open refinement in which no point belongs to more than $k+1$ sets.

We prove a single theorem that includes the two estimates in Gromov's questions. The target need not have any regularity beyond its covering dimension, and the same fiber satisfies both estimates. Moreover, it carries a probability measure with a sharp upper bound on the mass of each of its Borel subsets in terms of Hausdorff measure.

Throughout the paper, $m=n-k$ and $E$ is an equatorial $m$-sphere.
\begin{theorem}\label{main}
Let $n$ and $k$ be integers such that $0\le k<n$, and let $Y$ be a metric space of covering dimension at most $k$.
For every continuous $f:S^n\to Y$ there is a fiber $F$ with
\begin{equation}\label{joint}
 \sigma(F_r)\ge\sigma(E_r)\quad(r\ge0),
 \qquad \HH^m(F)\ge s_m .
\end{equation}
In fact there is a Borel probability measure $\nu$ supported on $F$ such that
\begin{equation}\label{dom}
 s_m\nu(A)\le\HH^m(A)\qquad(A\subseteq F\text{ Borel}).
\end{equation}
All the neighborhood bounds hold already for $\supp\nu$.
\end{theorem}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.1,>=Stealth,font=\small]
\begin{scope}
\clip (0,0) circle (1.36);
\fill[black!16] (-1.36,-.51) rectangle (1.36,.51);
\end{scope}
\draw[thick] (0,0) circle (1.36);
\draw[very thick] (-1.36,0)--(1.36,0);
\draw[dashed] (-1.26,.51) -- (1.26,.51);
\draw[dashed] (-1.26,-.51) -- (1.26,-.51);
\draw[->] (1.57,.85) node[above]{$E_r$} -- (1.0,.33);
\draw[->] (-1.55,-.72) node[left]{$E$} -- (-.72,0);
\node at (0,-1.69) {(a)};
\begin{scope}[xshift=4.1cm]
\draw[thick] (0,0) circle (1.36);
\draw[dashed,gray] (-1.36,0)--(1.36,0);
\draw[very thick] (-1.147,.73)--(1.147,.73);
\draw[->] (1.55,1.08) node[above]{$f^{-1}(y)$} -- (.65,.73);
\draw[->] (0,-1.40)--(0,1.58) node[above]{$f$};
\node at (0,-1.69) {(b)};
\end{scope}
\end{tikzpicture}
\caption{Side views of $S^2$ for $k=1$. (a) A neighborhood of the equator is a spherical band. (b) Fibers of coordinate projection are horizontal circles, degenerating to single points at the poles. The central fiber has the largest length and the largest neighborhoods.}
\label{fig:equator}
\end{figure}

The coordinate projection onto a $k$-dimensional space gives equality in the extremal problem (\cref{fig:equator}). In particular, the minimum of $\sup_{y\in Y}\HH^m(f^{-1}(y))$ over continuous maps to compact metric spaces of covering dimension at most $k$ is $s_m$, attained by projection onto the closed unit $k$-ball.

Gromov also studied projected fibers $p(f^{-1}(y))$, under cohomological hypotheses on $p$ and assumptions on the target \cite{GromovWaist}*{Sections 6.1--6.2}. The following result includes the nonzero even-degree case raised there, with no assumption that the source is a manifold.

\begin{corollary}\label[corollary]{projection}
Let $X$ be a compact space, let $Y$ be as in \cref{main}, and let $p:X\to S^n$ be a continuous map which is not homotopic to a constant. For every continuous function $f:X\to Y$, some projected fiber $F=p(f^{-1}(y))$
has all the properties in \cref{main}.
\end{corollary}

In particular, $p$ may be a map of nonzero integer degree from a closed oriented $n$-manifold to $S^n$, irrespective of its parity. No separation assumption on $X$ is needed.

The topological condition used by the proof is the following. It does not require the sets in the family to be fibers of a continuous map.

\begin{theorem}\label{relation}
Let $0\le k<n$ and let $Y$ be a compact metric space with $\dim Y\le k$. Suppose $\Gamma\subset S^n\times Y$ is closed and meets the graph of every continuous null-homotopic map $b:Y\to S^n$, that is, $\{(b(y),y):y\in Y\}$. Then some section
$F=\Gamma_y=\{a\in S^n:(a,y)\in\Gamma\}$ has all the properties
in \cref{main}.
\end{theorem}

To see that \cref{relation} implies \cref{projection}, restrict $Y$ to the compact image $f(X)$, a closed subspace of dimension at most $k$, and take $\Gamma=\{(p(x),f(x)):x\in X\}$. This set is compact, hence closed. If it misses the graph of $b$, then the segment from $p(x)$ to $-b(f(x))$ avoids the origin for every $x\in X$. Normalizing these segments gives a homotopy from $p$ to $-b\circ f$, contradicting the choice of $p$ if $b$ is null-homotopic. For \cref{main}, take $p$ to be the identity map of $S^n$.

The sharp neighborhood comparison for manifold targets was established by Karasev and Volovikov \cite{KarasevVolovikov}, and Matschke \cite{MatschkeWaist} obtained a parametrized version. The use of successive convex subdivisions in Gromov's original proof is closely related to techniques from mass partitions by iterated hyperplane cuts \cites{IteratedKRS,Thieves}. The Hausdorff measure question has a different history. For sufficiently generic smooth maps the bound follows from Almgren's min-max theory; in his collection of questions in 2014, Gromov \cite{GromovQuestions}*{Section 2.5} returned to the problem and emphasized the difficulties arising from irregular fibers. See also \cite{GromovMorse}*{Appendix, item 13}. Akopyan, Hubard, and Karasev \cite{AkopyanHubardKarasev} established the sharp ordinary Hausdorff measure bound for the zero fiber of odd functions using the Borsuk--Ulam theorem and a Crofton-type argument, and a positive dimensional bound for the Hausdorff waist of the cube with arbitrary polyhedral targets \cite{AkopyanHubardKarasev}*{Theorem 7.1}.

Guth \cite{GuthWaist} describes the waist inequality as \lq\lq one of the most underappreciated theorems in geometry.'' His survey discusses the contrast between Minkowski content and Hausdorff measure, and explains how techniques from waist inequalities led to combinatorial applications. For an affine map of a simplex to $\rr^d$, counting the $d$-faces that meet one fiber gives the simplicial depth of its image. This viewpoint underlies Gromov's topological first selection lemma \cite{GromovOverlap}, its simpler proofs \cites{KarasevSelection,MatousekWagner}, and further results on topological overlap \cites{DotterrerKaufmanWagner,NorinOverlap}. Klartag's sharp Minkowski waist of the cube \cite{KlartagWaist} generalizes Vaaler's theorem on linear sections. Waist estimates have also been applied to knot distortion, symplectic geometry, and dimensionality reduction \cites{PardonDistortion,SackelSongVarolgunesZhu,LuiDingHuangMcCann}.

Recent work includes codimension-two waists for covers of manifolds \cites{BaderSauerCodim,BaderSauer}, Hausdorff volume bounds for regular maps from locally symmetric spaces \cite{FraczykLowe}, and covering-number waists for maps between complexes with applications to mean dimension \cites{ShiTsukamoto,TsukamotoII,HuoOuyangShiTsukamoto}. In the last setting the fiber may depend on the scale.

The main idea of our proof is to separate the choice of a fiber from the estimates on its size. This point of view has also been useful in recent Tverberg-type results: a key step in \cite{Cores} is to find a fiber on which a cohomology class does not vanish. Here the property we want from a fiber is a mean value formula.

An equator is the boundary of a flat ball. For a smooth function on the ball, we can express the difference between its average on the equator and its value at the origin in terms of averages of second derivatives. We look for the same formula on a fiber, even though the fiber need not be smooth, let alone bound a flat ball. We need not find a particular flat ball. Instead we allow a probability distribution on points of the ball and planes perpendicular to those points.

The proof can be divided into three parts.
\begin{itemize}
\item In \cref{select}, convex separation reduces the existence of such a measure on a fiber to a problem of choosing vectors continuously. The trace condition guarantees at least $k+1$ favorable directions, while the target has dimension at most $k$. We use this difference of one to make continuous choices. Moving from the origin to the sphere gives a map forbidden by \cref{relation}.
\item In \cref{tube}, we express spherical neighborhoods in terms of a convex support function. The mean value formula compares the support functions on concentric spheres by Gaussian averaging. Comparing the change of this average with the change for an equator gives the sharp neighborhood inequalities.
\item In \cref{area}, the same formula gives two complementary estimates. A Gaussian test locates a plane near any sufficiently small set that carries enough mass. A polynomial test bounds the mass of the set by the volume of a patch of an equator. The Euclidean isodiametric inequality gives the sharp constant.
\end{itemize}

The mean value formula is motivated by controlled motion in tangent planes \cites{SonerTouzi2002,SonerTouzi2003,CoxRobinson} and linear constraints on occupation measures in stochastic control \cite{BhattBorkar}. Klartag \cite{KlartagComplex} used stochastic localization for waists of complex-analytic sets; see Eldan's survey \cite{EldanPathwise}*{Section 5.1.1}. Separation by functions with positive traces on families of planes also appears in work of Harvey and Lawson \cites{HarveyLawsonTrace,HarveyLawsonDual}; see \cite{MinimalHull}. Our proof works directly with two probability measures, without constructing a geometric evolution.

\section{A mean value formula in the ball}\label{select}

Consider the average of a smooth function on concentric copies of an equator in the ball.

Let $B$ be the closed unit ball in $\rr^{n+1}$. If $z\in B$ and
$P$ is orthogonal projection onto an $m$-plane in $z^\perp$, write
$\tr_P D^2\phi(z)$ for the sum of the second derivatives along an
orthonormal basis of that plane. At zero every $m$-plane is allowed.
The space $\G$ of pairs $(z,P)$ is compact, since $P$ is an
orthogonal projection of fixed rank and $Pz=0$ is a closed condition.

First consider an equatorial $m$-sphere $E$ in an $(m+1)$-dimensional linear space $V$. Let $p$ be uniform on $E$, let $r^2$ be independent of $p$ and uniform on $[0,1]$, and let $P$ project onto $V\cap p^\perp$. For a smooth function $\phi$, denote by $A(r)$ the average of $\phi(rp)$ over $p\in E$. For $r>0$, differentiation along the $m$ orthogonal tangent directions gives
\[
 \E_p\tr_P D^2\phi(rp)=\frac{m}{r}A'(r).
\]
To see this, consider a great circle of $rE$ parametrized by arc
length and passing through $rp$ with unit tangent vector $v$. Its
acceleration at that point is $-p/r$. The second derivative of $\phi$
along the circle is therefore
\[
 D^2\phi(rp)[v,v]-\frac1r\nabla\phi(rp)\cdot p.
\]
Summing over the $m$ tangent directions and averaging on $rE$,
the circle derivatives give the integral of the spherical Laplacian,
which is zero, while the radial derivative averages to $A'(r)$.
Integrating with respect to $r^2$ gives
\[
 A(1)-A(0)=\frac{1}{2m}\int_0^1 \E_p\tr_P D^2\phi(rp)\,2r\dd r.
\]
The identity expresses the change in the average between the origin and the equator entirely in terms of tangential second derivatives in the ball. It suggests looking for two measures, one supported on a section of $\Gamma$ and the other on pairs consisting of a point in the ball and a plane perpendicular to that point. We impose the same identity on these measures, without requiring any smoothness of the section or a fixed linear subspace containing it.

\begin{lemma}\label[lemma]{ball}
Under the hypotheses of \cref{relation}, some section $F$ carries
a probability $\nu$ for which there is a probability $\lambda$ on
$\G$ satisfying
\begin{equation}\label{formula}
 \int\phi(a)\dd\nu(a)-\phi(0)
   =\frac1{2m}\int\tr_P D^2\phi(z)\dd\lambda(z,P)
\end{equation}
for every smooth $\phi$ on a neighborhood of $B$.
\end{lemma}

Although both measures in the formula are unknown, they satisfy linear constraints. The factor $1/(2m)$ is forced by $\phi(z)=|z|^2$, and linear tests give $\int a\dd\nu(a)=0$. More importantly, if the trace of the Hessian of $\phi$ is nonnegative on every allowed plane, then its average on the section is at least its value at the origin. 

To prove the lemma, suppose no section carries such a measure. Separation will produce, for each section, a function that is positive at the origin, negative on the section, and has positive Hessian traces. The first two conditions say that any path from the origin on which the function does not decrease must avoid the section at its endpoint. The third condition is what allows us to construct these paths simultaneously and continuously in the parameter $y$.

\begin{proof}
If a nonempty section fails the lemma, a finite list of tests already
fails, by compactness of the two spaces of probabilities in the weak
topology. Each test imposes a closed condition on the pair
of measures, so if no pair satisfies all the identities, finitely
many already have no common solution. The vectors of differences between the two sides, one
coordinate for each test, form a compact convex set missing zero.
A linear functional separating this convex set from zero is a linear combination of the tests. Denote that combination by $\phi$. Strict separation gives
\[
 \max_{\Gamma_y}\phi-\phi(0)<\frac{1}{2m}
                         \min_{\G}\tr_P D^2\phi(z).
\]
Subtract $c|z|^2$ with $c$ strictly between the two sides, and adjust
the constant. This gives a function with
\begin{equation}\label{signs}
 \phi(0)>0,\qquad \phi|_{\Gamma_y}<0,\qquad
                  \tr_P D^2\phi(z)>0\quad((z,P)\in\G).
\end{equation}
For an empty section use $1+|z|^2$. Since $\Gamma$ is closed and the sphere is compact, a function negative on a section is also negative on all sections with labels in some open neighborhood of that label.

Suppose all sections fail. Choose a finite open cover by these
neighborhoods. Take a partition of unity on $Y$ for this cover.
One can normalize the distances to the complements, using one
for a member equal to $Y$. A positive weight therefore uses only a function valid at $y$.
Let $\phi_y$ be the corresponding convex combination of the finitely many functions.
All three inequalities in \eqref{signs} hold. The functions and
their derivatives depend continuously on the label $y$.

The directions of increase must vary continuously over $Y$. We use the following consequence of covering dimension instead of choosing eigenvectors.
If a continuous matrix $A$ on $Y$ has rank at least $k+1$ everywhere,
any continuous vector $g$ can be changed arbitrarily little,
continuously, so that $Ag$ never vanishes. First, a map to
$\rr^{k+1}$ can be approximated by one missing zero. Cover $Y$
by sets on which the map varies little and refine to a finite
open cover of multiplicity at most $k+1$ by the definition of
dimension \cite{Dimension}. Choose a sample value on each member
of the refinement and interpolate these values by normalizing distances
to the complements, as above. At each point, at most $k+1$ weights are nonzero. The image consequently lies in a finite union of affine subspaces of dimension at most $k$. A small translation can move the origin outside this union.

For the matrix assertion, cover $Y$ by finitely many compact sets
on each of which some fixed $(k+1)$-row, $(k+1)$-column minor is
invertible on a neighborhood. On each patch change the corresponding
$k+1$ rows of $Ag$ to avoid zero by the preceding approximation.
More precisely approximate these coordinates on $Y$, multiply the
correction by a cutoff equal to one on the patch and supported in
that neighborhood, and apply the inverse minor to obtain the change
of the chosen coordinates of $g$. Extend by zero outside.
Proceed one patch at a time, keeping the change small enough to
preserve nonvanishing on all previous patches.

We use this fact to move a point toward the boundary of the ball simultaneously for all $y\in Y$. Start at a fixed small nonzero point where all the functions are positive; such a point exists by compactness. We move $z=z(y)$ by steps perpendicular to $z$. A step of length $h$ increases $|z|^2$ by exactly $h^2$, regardless of its direction. Using the same length for each step ensures that at every stage all the points are on the same concentric sphere (\cref{fig:steps}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=2.25,>=Stealth,font=\small]
\pgfmathsetmacro{\hstep}{0.48}
\pgfmathsetmacro{\initial}{sqrt(1-2*\hstep^2)}
\pgfmathsetmacro{\middle}{sqrt(1-\hstep^2)}
\coordinate (O) at (0,0);
\coordinate (A) at (\initial,0);
\coordinate (B) at (\initial,\hstep);
\coordinate (C) at ({\initial-\hstep^2/\middle},{\hstep+\hstep*\initial/\middle});
\draw[gray,densely dashed] (O) circle (\initial);
\draw[gray,densely dashed] (O) circle (\middle);
\draw[thick] (O) circle (1);
\draw[gray] (O)--(A) (O)--(B) (O)--(C);
\draw[very thick,->] (A)--(B);
\draw[very thick,->] (B)--(C);
\draw pic[draw,angle radius=2mm] {right angle=O--A--B};
\draw pic[draw,angle radius=2mm] {right angle=O--B--C};
\fill (O) circle (.018) node[below left]{$0$};
\fill (A) circle (.018) node[below right]{$z$};
\fill (B) circle (.018) node[right]{$z+hv$};
\fill (C) circle (.018);
\node[anchor=south west] at (-.9,.98) {$S^n$};
\draw[->] (-.85,-.58) node[left]{$\phi_y>0$} -- (-.12,-.02);
\end{tikzpicture}
\caption{For each $y$, perpendicular steps of equal length increase the squared radius by equal increments, and $\phi_y$ does not decrease. The construction depends continuously on $y$.}
\label{fig:steps}
\end{figure}

Write $g=\nabla\phi_y(z)$
and let $H$ be the Hessian restricted to $z^\perp$, extended by
zero on the radial line. By compactness every trace
in \eqref{signs} is at least $2m\delta$ for some $\delta>0$.
Since the tangent space has dimension $n=m+k$, $H$ has at least
$k+1$ tangent eigenvalues at least $2\delta$: otherwise the trace on
the plane spanned by the $m$ smallest tangent eigenvectors would
be less than $2m\delta$. The essential point is the difference of one between the dimension of this subspace and the dimension of $Y$. Let $A$ be the positive part of $H-\delta I$,
obtained by replacing negative eigenvalues by zero. It depends continuously on $H$ since in the
Euclidean norm on matrix entries it is the nearest positive
semidefinite matrix, as one sees in an eigenbasis. Its image is tangent
to the sphere through $z$, every unit vector in this image has
second derivative at least $\delta$, and its rank is at least $k+1$.

Take $h^2=(1-r_0^2)/N$ with $r_0$ the initial radius and $N$
large. Perturb $g$ by less than $\delta h/4$ to $g'$ with $Ag'\ne0$.
Then $v=Ag'/|Ag'|$ is a continuous unit vector perpendicular to $z$.
Since $A$ is positive semidefinite, $g'\cdot v\ge0$ and hence
$g\cdot v\ge-\delta h/4$. The perturbation of the gradient may give a small negative first derivative, but the uniformly positive second derivative compensates for this loss.
Along the segment from $z$ to $z+hv$ the second derivative in
direction $v$ starts at least $\delta$ and remains at least
$\delta/2$ by uniform continuity, for all steps. Taylor's formula and perpendicularity give
\[
 |z+hv|^2=|z|^2+h^2,\qquad
 \phi_y(z+hv)-\phi_y(z)\ge -\frac{\delta h^2}{4}
                              +\frac{\delta h^2}{4}=0.
\]
After $N$ such steps all values are still positive at radius one.
Since $\phi_y$ is negative on $\Gamma_y$, the final
map $y\mapsto z(y)$ has a graph disjoint from $\Gamma$. It is homotopic
to a constant: the segments of each step avoid the origin because
the steps are perpendicular to $z$, and normalizing these segments
gives the required homotopy. This contradicts \cref{relation}.
\end{proof}

\subsection*{Concentric spheres}
The distribution $\lambda$ determines probability measures on smaller concentric spheres with the same mean value property. We can use these measures for comparisons without using topology again.
Testing on $b(|z|^2)$ gives
$b(1)-b(0)=\int b'(|z|^2)\dd\lambda$. Therefore, $|z|^2$ is uniform
on $[0,1]$. For a smooth $g$ on $[0,1]$ now test on
$\phi(z)\int_{|z|^2}^1 g(s)\dd s$. The mixed term vanishes
since $Pz=0$. Changing the order of integration gives
\[
 \int g(|z|^2)\phi(z)\dd\lambda=\int_0^1 g(s)M_s(\phi)\dd s,
\]
where
\begin{equation}\label{shell}
 M_s(\phi)=\phi(0)+\frac1{2m}
          \int_{|z|^2\le s}\tr_P D^2\phi\dd\lambda .
\end{equation}
This is continuous in $s$. It is integration against a probability
on $\sqrt s S^n$ for each $s$. Take $g$ nonnegative of
integral one supported in a shrinking interval about $s$. On the
left the corresponding probabilities concentrate on that sphere.
Compactness gives a weak limit and smooth tests determine it.

For $s=r^2>0$ write the resulting law as that of $rp$,
$p\sim\nu^r$. At radius one, $\nu^1=\nu$. The probabilities $\nu^r$ are
centered by the linear tests and depend weakly continuously on $r$.

Here are the two consequences we will use.
First, $\nu^r$ itself satisfies \eqref{formula}. Apply \eqref{shell}
at $s=r^2$ to $\phi(z/r)$, using a smooth extension outside the
smaller ball. The new $\lambda$ is the old one restricted to
$|z|\le r$, scaled to the unit ball and divided by $r^2$.
Second, subtracting \eqref{shell} at two radii gives
\begin{equation}\label{order}
 \int \phi(rp)\dd\nu^r(p)\le\int \phi(p)\dd\nu(p)
 \qquad(0<r<1)
\end{equation}
if $\tr_P D^2 \phi\ge0$ on the ball for every admissible $P$.
All these identities apply to $C^2$ tests by smooth approximation,
so we may also use \eqref{order} for such tests. The trace sign
is only needed after passing to the limit.

\section{Averaging the support function}\label{tube}
Assume $k>0$. We first prove the neighborhood inequality. There
are two scales in this argument: $r$ is the radius of a concentric
sphere from \cref{select}, and $t$ will denote the spherical radius
of a neighborhood. The support function converts the geometric
neighborhood problem into an inequality for a convex function.
For a probability $\mu$ on $S^n$ write
\[
 q_\mu(x)=\max_{p\in\supp\mu}x\cdot p
                       \qquad(x\in\rr^{n+1}).
\]
This function is convex and $1$-Lipschitz. If $\mu$ is centered then $q_\mu\ge0$. For unit $x$ the support function is the cosine of the distance to $\supp\mu$ (\cref{fig:support}). In particular, enlarging the support function at a point means decreasing its distance to the support.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.65,>=Stealth,font=\small]
\coordinate (O) at (0,0);
\coordinate (X) at (1.4,0);
\coordinate (P) at ({1.4*cos(42)},{1.4*sin(42)});
\coordinate (Q) at ({1.4*cos(42)},0);
\draw[gray] (O) circle (1.4);
\draw[gray] (O)--(P);
\draw[->,thick] (O)--(X) node[right]{$x$};
\draw[very thick] (O)--(Q) node[midway,below]{$q_\mu(x)$};
\draw[dashed] (P)--(Q);
\draw[thick] (X) arc[start angle=0,end angle=42,radius=1.4];
\draw pic[draw,angle radius=5mm,"$t$",angle eccentricity=1.25] {angle=X--O--P};
\foreach \a in {42,77,120,164,210,255,294} {\fill ({1.4*cos(\a)},{1.4*sin(\a)}) circle (.033);}
\node[above right] at (P) {$p$};
\node[below left] at (O) {$0$};
\draw[->] (-1.95,1.35) node[above]{$\supp\mu$} -- ({1.4*cos(120)},{1.4*sin(120)});
\end{tikzpicture}
\caption{For a point $x$ on the unit sphere, the nearest point $p$ of the support maximizes $x\cdot p$. The length of its projection onto the line through $x$ is $q_\mu(x)=\cos t$ for the spherical distance $t$ (shown when $t\le\pi/2$).}
\label{fig:support}
\end{figure}
 It is lower semicontinuous in $(\mu,x)$ since an
open cap meeting a support has positive mass.

In particular, for $0\le t\le\pi/2$ the measure of the closed $t$-neighborhood of
$\supp\mu$ is the probability that $q_\mu(x)\ge\cos t$ for a
uniform point $x\in S^n$. We will compare these probabilities to the corresponding ones for the equator. Gaussian averaging gives a smooth convex function, whose Hessian trace on any subspace is bounded above by the full Laplacian. This lets us apply the mean value formula to compare the inner and outer supports.

Write $G$ for a standard Gaussian vector in $\rr^{n+1}$. The parameter $c$ controls the size of the perturbation; we will choose it to match the spherical neighborhood radius.
\begin{lemma}\label[lemma]{finite}
For $0<r<1$, $c\ge0$ and $x\in\rr^{n+1}$,
\[
  r q_{\nu^r}(x)+c(1-r^2)
    \le \E q_\nu(x+\tau G),\qquad \tau^2=c^2(1-r^2)/m .
\]
\end{lemma}
\begin{proof}
Let $Q=q_\nu$ and $U(y,s)=\E Q(y+\sqrt{s}\,G)$ for $s>0$.
This is convex in $y$ and at least $Q(y)$. Differentiating the
Gaussian density gives $2U_s=\Delta U$. Fix $z_0=rp_0$ with
$p_0\in\supp\nu^r$. For $z\in\supp\nu$ use $z$ itself in the maximum,
so $Q(x+c(z-z_0))\ge x\cdot z+c(1-z_0\cdot z)$. This gives a lower estimate for the support function on the boundary of the ball. To transfer it to the interior using the mean value formula, we allow the variance of the Gaussian average to increase inwards. We choose the coefficient so that taking the tangential trace introduces the negative of the full Laplacian of the Gaussian average. Convexity is then enough to control the sign. Put
\[
 \psi(z)=U\big(x+c(z-z_0),\,\tau_z^2+\eps\big)
             -x\cdot z+c z_0\cdot z-c,\qquad
              \tau_z^2=c^2(1-|z|^2)/m .
\]
The inequality on the boundary gives $\psi\ge0$ on $\supp\nu$.
Along $P\subset z^\perp$ the first derivatives of $\tau_z^2$ vanish,
so
\[
 \tr_P D^2\psi=c^2(\tr_P D_y^2 U-2U_s)
             =c^2(\tr_P D_y^2 U-\Delta U)\le0 .
\]
Hence $(-\psi)_+^3$ has nonnegative traces, since composition of
$-\psi$ with the convex nondecreasing function $u\mapsto u_+^3$
preserves this property. It is zero on the outer support, so
\eqref{order} forces it to be zero on the inner support, in
particular at $z_0$. Let $\eps\downarrow0$
and maximize over $p_0$.
\end{proof}

\subsection*{Averaging over directions}

To obtain a comparison of probabilities we will use smooth
nondecreasing functions approximating the indicator of
$[\cos t,1]$. We first derive the infinitesimal form of
\cref{finite} as the concentric radius $r$ tends to one.
Write $I_K(\mu)=\int K(q_\mu(x))\dd\sigma(x)$. For $K$ smooth
on the real line set
\begin{equation}\label{operator}
 \LL_c K(q)=c^2(1-q^2)K''(q)+(2mc-mq-nc^2q)K'(q).
\end{equation}
\begin{lemma}\label[lemma]{first}
If $K$ is nondecreasing, then for every $c\ge0$,
\begin{equation}\label{comparison}
 \limsup_{r\uparrow1}\frac{I_K(\nu^r)-I_K(\nu)}{1-r}
                     \le -\frac1m I_{\LL_c K}(\nu).
\end{equation}
\end{lemma}
\begin{proof}
Take $c>0$, $Q=q_\nu$ and $\tau$ as in \cref{finite}. Put
\[
 U_r(x)=\E Q(x+\tau G),\qquad W_r(x)=\frac{U_r(x)-c(1-r^2)}r,
 \qquad J(r)=\int K(W_r)\dd\sigma .
\]
Then $I_K(\nu^r)\le J(r)$ with equality at one. For $r<1$ the
Gaussian derivative gives $\partial_rU_r=-(c^2r/m)\Delta U_r$.
On the unit sphere write $U_\rho,U_{\rho\rho}$ for the first two
radial derivatives of $U_r$. Then
\[
 \Delta U_r=\Delta_S U_r+nU_\rho+U_{\rho\rho}.
\]
Each unit-speed great circle adds an acceleration $-x$
to the second derivative in its tangent direction.
By integration by parts on the sphere,
\begin{align*}
 mJ'(r)&=\int(2mc-mW_r/r-c^2 nU_\rho-c^2 U_{\rho\rho})
                                    K'(W_r)\dd\sigma\\
 &\quad +\frac{c^2}r\int K''(W_r)|\nabla_S U_r|^2\dd\sigma.
\end{align*}
Equivalently, the integration here just uses that the average of
the second derivative of $K(W_r)$ on a great circle is zero.
Average this over orthonormal frames.

Almost every $x$ has a unique maximizing point $p(x)$ for $Q(x)$.
By convexity on each coordinate line and Fubini,
the coordinate derivatives exist almost everywhere in space.
Each determines the corresponding coordinate of any maximizer,
whose linear function touches the graph from below.
Pass to the sphere by homogeneity. By compactness all maximizers
near such an $x$ tend to $p(x)$.

Write $q=Q(x)$ and $p'=p(x+\tau G)$. By bounded difference
quotients $\nabla U_r=\E p'$, so $U_\rho\to q$ and
$|\nabla_S U_r|^2\to 1-q^2$ almost everywhere as $r\uparrow1$.
The radial second derivative tends to zero as well.
In fact, differentiating the Gaussian density in the last average,
\[
 U_{\rho\rho}=\E\left[(x\cdot G)\frac{x\cdot p'-q}{\tau}\right].
\]
By maximality at the two points,
$0\le q-x\cdot p'\le\tau G\cdot(p'-p(x))$.
The integrand tends to zero and is bounded by $2|G|^2$.

Since $W_r\to q$, dominated convergence gives
$mJ'(1-)=I_{\LL_c K}(\nu)$, using the mean value theorem at
the endpoint. This proves \eqref{comparison} for $c>0$ and
then also for $c=0$ by continuity in $c$.
\end{proof}

\subsection*{From smooth tests to every radius}
For $0<t<\pi/2$ let $H(t)=\sigma(E_t)$. Spherical coordinates give
\begin{equation}\label{drift}
 H'(t)=C_{m,k}\cos^m t\sin^{k-1}t,\qquad
 \frac{H''(t)}{H'(t)}=(k-1)\cot t-m\tan t .
\end{equation}
$x=w\cos t+v\sin t$ with $w\in E$ and $v$ unit in its
orthogonal complement has volume factor $\cos^m t\sin^{k-1}t$.

We look for a worst deficit among all measures satisfying the mean value formula and all neighborhood radii. Since the rescaled inner measures belong to the same class, this choice turns our estimate on the change of a support function into an inequality at the extremal measure. After smoothing the indicator, such a
deficit would give two incompatible inequalities. Replacing its
measure by the one on an inner sphere cannot increase the deficit,
so the infinitesimal comparison in \eqref{comparison} imposes one
sign condition. Varying the neighborhood radius gives a second
condition, with the opposite sign after an appropriate choice of $c$.

Let $\mathcal C$ be the set of probabilities on $S^n$ satisfying
\eqref{formula} with some $\lambda$. It is compact, as the
projection of the compact set of pairs satisfying all the
identities. Each rescaled inner law is in $\mathcal C$.
Fix a smooth nondecreasing $\chi$ equal to zero up to zero and
one from one onwards. For $q\in[0,1]$ and $0<\eps<1$ set
\[
 h_t(q)=q\sin t-\sqrt{1-q^2}\cos t,\qquad
 K_t(q)=\chi\left(1+\frac{h_t(q)}{\eps}\right).
\]
The first unit vector is $(q,\sqrt{1-q^2})$ and the second is
$(\cos t,\sin t)$. Their determinant $h_t(q)$ is nonnegative
exactly when $q\ge\cos t$. The functions $K_t$ approximate the closed-neighborhood indicator from above.
Minimize $I_{K_t}(\nu)-H(t)$ over $\nu\in\mathcal C$ and
$0\le t\le\pi/2$. This function is lower semicontinuous.
Use lower semicontinuity of $q_\nu$, monotonicity and Fatou's lemma.
At zero the difference is nonnegative, and at $\pi/2$ it is
zero since every law is centered and has nonnegative support
function.

A negative minimum would occur at an interior $t$, where $K_t$
is smooth on $[0,1]$, constant near one, and has a smooth
nondecreasing extension to the real line. For the minimizing law
write $I_K=I_K(\nu)$. Varying $t$ gives
\[
 I_{\partial_t K_t}=H'(t)>0,\qquad
 I_{\partial_t^2 K_t}\ge H''(t).
\]
Moving to any inner law gives $I_{K_t}(\nu^r)\ge I_{K_t}(\nu)$,
so \eqref{comparison} yields $I_{\LL_c K_t}\le0$.

We now express the infinitesimal comparison in terms of the
neighborhood radius instead of the value of the support function.
Put $D_q=\sqrt{1-q^2}\,\partial_q$. Differentiating $h_t$ gives
$D_qh_t=\partial_t h_t$, so $D_qK_t=\partial_t K_t$ and
$D_q^2K_t=\partial_t^2K_t$. Since
$D_q^2=(1-q^2)\partial_q^2-q\partial_q$, \eqref{operator} becomes
\begin{equation}\label{match}
 \LL_c K_t=c^2\partial_t^2K_t-B(q)\partial_t K_t,\qquad
 B(q)=\frac{(m+(n-1)c^2)q-2mc}{\sqrt{1-q^2}}.
\end{equation}
The product in the second term vanishes near $q=1$. The reason for allowing the free parameter $c$ in the Gaussian comparison is that it lets us match the equatorial derivative at the threshold $q=\cos t$. Choose $c=\cos t$ and hold it fixed. By \eqref{drift},
$B(c)=c^2 H''(t)/H'(t)$. Moreover $B$ is strictly increasing, since
\[
 (1-q^2)^{3/2}B'(q)
      =m+(n-1)c^2-2mcq\ge m(1-c)^2>0.
\]
Wherever $\partial_t K_t>0$ we have $q<c$, on a set of positive
measure. This is why we smoothed from above. Combining the three inequalities gives
\[
     0\ge I_{\LL_c K_t}>
        c^2H''(t)-B(c)H'(t)=0 .
\]
This contradiction proves the bound for every member of
$\mathcal C$, in particular for our original probability.
Let $\eps\downarrow0$ to obtain the closed tube estimates.
Taking smaller radii gives the open estimates for positive
radii, including $\pi/2$. Larger radii follow by monotonicity.
At zero the model has zero area.

\section{Hausdorff measure}\label{area}

For this section all distances are chordal. This does not change Hausdorff measure, since $2\sin(r/2)/r\to1$ as $r\to0$. A bound on the mass of a ball of radius $\ell$ would give a lower bound on Hausdorff measure, but generally not with the sharp constant. The definition of Hausdorff measure allows covers by sets of arbitrary shapes. We will compare the mass of every sufficiently small set with the volume of an $m$-dimensional ball of the same diameter.
Sets of sufficiently small mass already satisfy this bound. For
the remaining sets the proof has two steps. First, a Gaussian
test shows that a small set carrying sufficiently much mass is
well approximated by a single linear $(m+1)$-dimensional subspace,
after discarding a set of arbitrarily small measure. Second, a
sharp bound on polynomial moments lets us compare its mass with
the volume of a nearby patch of an equator. The usual Euclidean
isodiametric inequality then gives the sharp constant.

\subsection*{One bound at all scales}
A spatial scale $\ell$ corresponds to a change of squared radius of order $\ell^2$. The radial probability of such a shell is of order $\ell^2$. If a small piece of the fiber has mass at least a constant times $\ell^m$, we will show that a portion of the shell has mass at least a constant times $\ell^{m+2}$. To obtain a squared distance of order $\ell^2$ after averaging on this portion, we need an error bound of order $\ell^{m+4}$.
To measure the cost of missing a plane at just the right scale,
fix $a\in S^n$ and put
\[
 s=1+\eps-|z|^2,\qquad u=|z-a|^2,\qquad
 K=s^{-m/2}\exp(-mu/(2s)),\qquad \eps>0 .
\]
This is Huisken's Gaussian monotonicity calculation
\cite{Huisken} in ball coordinates. A Gaussian of width $\sqrt s$
has height $s^{-m/2}$. The exponent cancels all but the squared normal error.
Use primes for derivatives along a unit vector $v$ perpendicular
to $z$. Then $s'=0$, $s''=-2$, $u'=-2v\cdot a$, and $u''=2$.
It follows that
\[
 (\log K)'=\frac{m(v\cdot a)}s,\qquad
 (\log K)''=-\frac{mu}{s^2}.
\]
In the second derivative the terms $m/s$ and $-m/s$ cancel.
Now $K''/K-(\log K)''=((\log K)')^2$.
Summing over an orthonormal basis of $\im P$ gives
\begin{equation}\label{gauss}
 \frac1{2m}\tr_P D^2 K
   =-\frac m2\,\frac{K}{s^2}\,|(I-P)(z-a)|^2 .
\end{equation}
By \eqref{formula} the integral of the negative of this expression
against $\lambda$ is at most $K(0)\le1$, since the boundary values
are nonnegative. Set $\eps=0$ by Fatou's lemma, ignoring the null
set $|z|=1$. Write
\[
 T_j(a)=\frac m2\int_{0<s\le1/j}
              \frac{K}{s^2}\,|(I-P)(z-a)|^2\dd\lambda,\qquad
                         s=1-|z|^2 .
\]
These are Borel functions bounded by one and decreasing to zero
at every $a$. The part of the sphere on which the normal
error in sufficiently thin shells is small exhausts the sphere.
The smallness of this error is useful only if the same plane works for all points of a small set. We achieve this by integrating over a common portion of the ball and then averaging orthogonal projections. The trace of the resulting matrix is fixed, so the leading eigenspace gives a single plane for the entire set.

\begin{lemma}\label[lemma]{flat}
Fix $c_*>0$, $\gamma>0$, and put
$E_j=\{a:T_j(a)\le\gamma^2\}$.
If a Borel set $A\subset E_j$ has diameter at most $\ell$ and
$\nu(A)\ge c_* \ell^m$, there is an $(m+1)$-space $V$ such that
\[
          \dist(a,V)\le C_{m,c_*}\gamma \ell\qquad(a\in A),
\]
for every sufficiently small $\ell>0$ depending only on $j,m,c_*$.
\end{lemma}
\begin{proof}
Write $K_\eps^b$ for the preceding Gaussian with pole $b\in A$.
The mean of this test over the spherical laws in \eqref{shell}
decreases outwards by \eqref{gauss}, so its integral over
the shell $D=\{\ell^2\le1-|z|^2\le2\ell^2\}$ satisfies
\[
 \ell^2\int K_\eps^b\dd\nu\le
        \int_D K_\eps^b\dd\lambda\le \ell^2
\]
by the uniform law of $|z|^2$. For $\eps=\ell^2$ the left side is
at least $\beta \ell^2$ with $\beta=c_*e^{-m/2}$.

At least half this amount comes from within distance $R\ell$ of $b$,
for a fixed large $R$. On $D$ both variances are of order $\ell^2$, and the difference
of their reciprocals is of order $\ell^{-2}$. Consequently
\[
 \frac{K_{\ell^2}^b}{K_{2\ell^2}^b}
          \le C_m\exp\left(-c_m|z-b|^2/\ell^2\right)
\]
for positive dimensional constants. Choose $R$ so that outside
that ball the ratio is at most $\beta/2$,
and use the upper bound for the wider Gaussian. Since
$K_{\ell^2}^b\le \ell^{-m}$, this gives
\[
 D'=D\cap\{|z-b|\le R\ell\},\qquad
                  \lambda(D')\ge(\beta/2)\ell^{m+2}.
\]
Now $|z-a|\le (R+1)\ell$ throughout $D'$ for \emph{every} $a\in A$.
On this portion of the shell, $K_0^a\ge c_{m,c_*}\ell^{-m}$ there. For $2\ell^2\le1/j$ the
definition of $T_j$ gives
\[
 \int_{D'} |(I-P)(z-a)|^2\dd\lambda
        \le C_{m,c_*} \ell^{m+4} T_j(a)\qquad(a\in A).
\]
Divide by $\lambda(D')$. The average squared distance from each
$a$ to $z+\im P$ is at most $C_{m,c_*}\ell^2\gamma^2$.
The same bound holds for the larger linear span of $z$ and $\im P$.

For each pair in $D'$ the projection onto the linear span of
$z$ and $\im P$ is $P+zz^\top/|z|^2$. Average these projections
over $D'$
using the normalized restriction of $\lambda$ and call the result
$M$. We have
$\tr M=m+1$, $0\preceq M\preceq I$ and
\[
          a^\top(I-M)a\le C\gamma^2 \ell^2
                              \qquad(a\in A).
\]
Take $V$ spanned by $m+1$ leading eigenvectors of $M$.
Every remaining eigenvalue is at most $(m+1)/(m+2)$
by the trace. Hence $\dist(a,V)^2\le(m+2)a^\top(I-M)a$
for every $a$. This is the assertion.
\end{proof}

\subsection*{A sharp upper bound for moments}

A set carrying appreciable mass is now close to an equatorial sphere, but closeness alone gives no upper bound on its mass. We need a second estimate that relates the distribution of $\nu$ near that equator to its ordinary spherical volume. We use polynomials that concentrate near
a point as their degree grows. For $a,p\in S^n$ put $q=a\cdot p$. Powers of $1+q$ concentrate near $a$, and
$1+q$ divides the factor $1-q^2$ in the spherical Laplacian.
For each integer $i\ge0$ let
$B_i(q)=c_i((1+q)/2)^i$
have mean one on a great $m$-sphere through $a$. The key is that
their average under our measure cannot exceed their model average:
\begin{equation}\label{moment}
              \int B_i(a\cdot p)\dd\nu(p)\le1
                          \qquad (i\ge0).
\end{equation}
The cases $i=0,1$ follow from normalization and centering.
On the model sphere the Laplacian on a coordinate is
$L_m=(1-q^2)\partial_q^2-mq\partial_q$, by differentiating
along the $m$ great circles of an orthonormal frame. With
$d_i=i(i+m-1)$,
\begin{equation}\label{normal}
 L_mB_i=d_i(B_{i-1}-B_i),\qquad
 \frac{c_i}{c_{i-1}}=\frac{m+i-1}{m/2+i-1}.
\end{equation}
For $b_i=((1+q)/2)^i$, differentiation gives
$L_m b_i=i(i-1+m/2)b_{i-1}-d_i b_i$.
Its average on the equator is zero, so the ratio of the
normalizing constants follows without evaluating an integral.

Take $i\ge2$ and $\alpha=d_i/m>2$. The choice of $\alpha$
cancels the term involving $B_i$ in the estimate for the trace,
leaving the polynomial of one degree less. Write $z=rp$ with $r>0$.
Test \eqref{formula} on $\phi(z)=r^\alpha B_i(q)$,
extended by zero at zero, where it is $C^2$. For $Pz=0$,
\[
 \tr_P D^2\phi
 =r^{\alpha-2}\big(m\alpha B_i+|Pa|^2 B_i''-mqB_i'\big)
 \le d_i r^{\alpha-2}B_{i-1}.
\]
Here $|Pa|^2\le1-q^2$ and $B_i''\ge0$.
Induct simultaneously for all laws satisfying \eqref{formula},
so \eqref{moment} for $i-1$ holds on every smaller sphere after
rescaling. Since $r^2$ is uniform and, by the product tests giving \eqref{shell}, integration of a continuous angular test at radius $r$ is integration against $\nu^r$, the right side of \eqref{formula} is at most
\[
                  \frac{d_i}{2m}\int_0^1 r^{\alpha-2}2r\dd r=1 .
\]
This proves \eqref{moment}. To use these polynomials as kernels
we also need to know how concentrated they are. For $w$ uniform on the model sphere
reweighted by $B_i(a\cdot w)$, the next normalization ratio gives
\begin{equation}\label{concentrate}
       \E |w-a|^2=4(1-c_i/c_{i+1})=2m/(i+m).
\end{equation}

\subsection*{The sharp constant}
Let $\omega_m$ be unit ball volume and take
$c_*=\omega_m/(2^m s_m)$.
Fix $0<\eta<1/4$ and then $\gamma>0$ so small that
\cref{flat} guarantees distance at most $\eta^2 \ell$.
The Borel sets $E_j$ increase to the entire sphere.
For a set $A$ as in the lemma let $E$ be the unit sphere of
$V$ and $U=\{w\in E:\dist(w,A)<\eta \ell\}$.

We compare $\nu(A)$ to the volume of $U$ by counting the
contribution of the same kernel in two ways. Centering the kernel
near each point of $A$ puts almost all its mass in $U$.
Centering it at each point of $U$ instead allows us to use \eqref{moment}. \Cref{fig:patch} illustrates the two scales in this comparison: the distance to the equator is much smaller than the width of the patch.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.05,>=Stealth,font=\small]
\draw[gray,thick] (-3.0,0) -- (3.0,0) node[right]{$E$};
\draw[black!45,line width=4pt] (-2.18,0)--(2.16,0);
\node[below] at (-2.03,-.08) {$U$};
\foreach \xx/\yy in {-1.55/.32,-.95/-.21,-.47/.26,.02/-.33,.52/.32,1.0/-.22,1.52/.16}{
\draw[gray,dashed] (\xx,\yy)--(\xx,0);
\fill (\xx,\yy) circle (1.6pt);
}
\node[above] at (-1.55,.36) {$a$};
\node[below] at (-1.55,-.05) {$b$};
\draw[<->] (-1.55,.75)--(1.52,.75) node[midway,above] {scale $\ell$};
\draw[<->] (1.52,-.62)--(2.16,-.62) node[midway,below] {$\eta\ell$};
\draw[->] (2.3,.82) node[right]{$A$} -- (1.52,.16);
\end{tikzpicture}
\caption{A set $A$ of diameter at most $\ell$ lies within distance of order $\eta^2\ell$ of the equator. The patch $U$ captures almost all the mass of a kernel centered at $a$. The distances are exaggerated.}
\label{fig:patch}
\end{figure}

Set $i=\lceil\eta^{-3}\ell^{-2}\rceil$. For each $a\in A$ write
its projection as $\rho b$, $b\in E$. Then
\[
    1-\rho\le\eta^4 \ell^2,\quad |a-b|\le2\eta^2 \ell,\quad
    B_i(a\cdot w)\ge\rho^i B_i(b\cdot w)\ge(1-2\eta)B_i(b\cdot w).
\]
Draw $w$ with density $B_i(b\cdot w)$ relative to uniform
probability on $E$. By \eqref{concentrate} and Markov's inequality
at radius $\eta \ell/2$, this point is in $U$ with probability at
least $1-8m\eta$. The preceding inequalities therefore give
\[
 (1-C_m\eta)\nu(A)
 \le \frac1{s_m}\int_A\int_U B_i(a\cdot w)\dd\HH^m(w)\dd\nu(a).
\]
Reverse the order of integration and use \eqref{moment} with
pole $w$ to bound the inner integral over $A$ by one. This gives
\begin{equation}\label{area-patch}
             (1-C_m\eta)\nu(A)\le\HH^m(U)/s_m .
\end{equation}

The patch has diameter at most $(1+2\eta)\ell$. For $(1+2\eta)\ell<1$
project it onto its tangent plane at any point of the patch.
The inverse has Lipschitz constant at most $\big(1-(1+2\eta)^2\ell^2\big)^{-1/2}$,
by writing the sphere as the graph of $\sqrt{1-|x|^2}$
on the disk of radius $(1+2\eta)\ell$. The Euclidean isodiametric inequality
bounds the volume of the projection by $\omega_m\big((1+2\eta)\ell/2\big)^m$.
Its difference set lies in a ball of radius $(1+2\eta)\ell$ and
has at least $2^m$ times its volume by Brunn--Minkowski.
It follows for $\ell\le\eta$ and small $\eta$ that
\[
       s_m\nu(A)\le (1+C_m\eta)\omega_m(\ell/2)^m.
\]
This is automatic below the mass threshold, by the choice of $c_*$.
Singletons have zero mass
since $B_i(1)=c_i\to\infty$ by \eqref{normal}.
For any Borel set $B$ intersect $B\cap E_j$ with the closures
of the members of any sufficiently fine countable cover of $B$.
Use the bound on each intersection with its own diameter and
sum. Taking the infimum and then letting the mesh decrease
to zero gives $s_m\nu(B\cap E_j)\le(1+C_m\eta)\HH^m(B)$.
Let $j\to\infty$ and then $\eta\downarrow0$. This proves
\eqref{dom}, finishing \cref{relation} and hence
\cref{main,projection}. For $k=0$, \eqref{dom} gives $\nu=\sigma$
and $F=S^n$, as required also for neighborhoods.

\section{Sharpness}\label{sharp}

For $k>0$ and coordinate projection with kernel $L$, every nonempty
fiber has the form
\[
              F_\theta=\cos\theta\,(S^n\cap L)+\sin\theta\, b
\]
with $b$ a unit vector orthogonal to $L$ and
$0\le\theta\le\pi/2$. Its Hausdorff measure is
$s_m\cos^m\theta$. Conditional on its length $R>0$, the
projection of a uniform $x$ onto $L\oplus\rr b$ has uniform
direction. Its latitude $\phi$ relative to $L$ has density
proportional to $\cos^m\phi$ on $[-\pi/2,\pi/2]$, and the
support function of $F_\theta$ at $x$ is $R\cos(\phi-\theta)$.
For $0<r<\pi/2$, the requirement $R\cos(\phi-\theta)\ge\cos r$
selects no latitudes or an interval centered at $\theta$ cut
down to this latitude range. Its probability is largest at
zero because the density is even and decreases away from zero.
The comparison is immediate at $r=0$ and $r\ge\pi/2$.
The central fiber maximizes both quantities, at every
scale, with equality in \eqref{joint}.

\bibliography{waist}
\end{document}